\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[left=28mm,right=28mm,top=25.5mm,bottom=26mm,headheight=14pt,headsep=13pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs}
\usepackage{fancyhdr,xcolor}
\usepackage[unicode,bookmarksnumbered=true]{hyperref}
\definecolor{navy}{HTML}{184760}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=navy,urlcolor=navy,
pdftitle={A bound on the sum of subset gcds in the lonely runner problem},
pdfauthor={Luca Pezzullo},
pdfsubject={Number theory. The lonely runner problem},
pdfkeywords={lonely runner conjecture, geometry of numbers, subset gcds, lattice sections, subgaussian rounding}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\U}{\mathcal U}
\newcommand{\dd}[1]{\left\lVert #1\right\rVert_{\T}}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\ee}{\mathrm{e}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\DeclareMathOperator{\covol}{covol}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\proj}{proj}
\DeclareMathOperator{\spanR}{span}
\begin{document}
\thispagestyle{empty}
\begin{center}
{\LARGE\bfseries A bound on the sum of subset gcds\\[3pt]
in the lonely runner problem\par}
\vspace{12pt}
{\large Luca Pezzullo\par}
\vspace{4pt}
University of Padova, Italy\\
\href{mailto:luca.pezzullo@unipd.it}{\texttt{luca.pezzullo@unipd.it}}\\[5pt]
December 19, 2026
\end{center}
\vspace{3pt}
\begingroup\small
\noindent\emph{Preface on the use of AI.}
This work was developed with extensive use of OpenAI ChatGPT. AI systems contributed to the mathematical arguments, the proofs and their internal review, the design and execution of computational checks, and the preparation of the English text and \LaTeX{} source. The proofs do not require any computer calculation.\par
\endgroup

\begin{abstract}
\noindent
Let $v_1,\ldots,v_n$ be the distinct positive integer speeds of a counterexample to the lonely runner conjecture with the least possible number of speeds, normalized to have gcd one. We prove that the sum of the gcds of all nonempty subsets of these speeds is less than $(An)^{n-1}$, where $A=\mathrm e\sqrt{20/\pi}<6.86$. This reduces the leading term in the logarithm of the bound of Malikiosis, Santos and Schymura from $2n\log n$ to $n\log n$. We express each subset gcd through a section of a projected lattice. To bound all the sections, we fix some coordinates and average the rounding error over a translate of a subtorus. A determinant inequality controls the measure of the admissible phases. The proof uses the subgaussian rounding theorem of Letwin, Reis and Rothvoss. We also give a separate Fourier bound that suffices in small dimensions.
\end{abstract}
\begingroup\small
\par
\endgroup

\section{Introduction}\label{sec:intro}

Write $\T=\R/\Z$, let $\dd{x}$ be the distance to the nearest integer, and put $[n]=\{1,\ldots,n\}$. In the integer formulation of the lonely runner conjecture one asks whether
\begin{equation}\label{eq:lrc}
       M(v):=\max_{t\in\T}\min_{i\in[n]}\dd{tv_i}\ \ge\ \frac{1}{n+1}
\end{equation}
for every vector $v$ of $n$ distinct positive integers. The stationary runner is included in $n+1$. Multiplication of all speeds by the same positive integer preserves $M(v)$, since multiplication by that integer maps $\T$ onto itself.

Call $v$ a \emph{first counterexample} if \eqref{eq:lrc} fails for $v$ and holds for every list of fewer than $n$ distinct positive integer speeds. Call $v$ \emph{primitive} if $\gcd(v_1,\ldots,v_n)=1$. For $\varnothing\ne S\subseteq[n]$ set
\[
           g_S=\gcd(v_i:i\in S),\qquad
           H(v)=\sum_{\varnothing\ne S\subseteq[n]}g_S .
\]
The singleton terms alone contribute $\sum_i v_i$.

\begin{theorem}\label{th:main}
Every primitive first counterexample with $n$ speeds satisfies
\begin{equation}\label{eq:main}
             H(v)<(An)^{n-1},\qquad A=\ee\sqrt{20/\pi}<6.86.
\end{equation}
\end{theorem}

The case $n=1$ of \eqref{eq:lrc} is immediate, so we assume $n\ge2$.
The theorem gives a finite reduction with a simple integer cutoff.

\begin{corollary}\label{cor:finite}
Suppose \eqref{eq:lrc} holds for all lists of fewer than $n$ speeds. To establish it for $n$ speeds it suffices to check primitive lists with $H(v)<(7n)^{n-1}$. In particular, it suffices to check primitive lists with $\max_i v_i<(7n)^{n-1}$.
\end{corollary}

\begin{proof}
Divide any counterexample by its gcd and apply Theorem~\ref{th:main} and $\max_i v_i\le H(v)$.
\end{proof}

\subsection{Comparison with earlier work}

Tao \cite[Theorem 1.4]{Tao} gave a finite reduction with speeds bounded by $n^{O(n^2)}$. Giri and Kravitz \cite{GK} obtained a reduction using high-volume subtori. Malikiosis, Santos and Schymura \cite[Theorem A and Corollary 2.3]{MSS} bounded the same sum $H(v)$ by
\[
                         \binom{n+1}{2}^{n-1}
\]
and identified it with a lattice point count in the associated zonotope. Their $n+1$ runners correspond to $n$ positive speeds here. The threshold in \eqref{eq:main} is smaller for every $n\ge13$. The logarithm of our threshold is $n\log n+O(n)$, compared with $2n\log n+O(n)$ for the displayed bound. This comparison concerns the size of the search region. It gives no corresponding running time for an exhaustive search.

We use the separation argument of Giri and Kravitz \cite[Lemma 3.3]{GK} in the form given by Allikvere \cite[Lemma 3.3]{All}. Allikvere uses projected lattices and smaller instances of the conjecture to bound the product of the speeds. Here we retain the covolumes of sections of all ranks to control the gcd of every subset. The main external input is the rounding theorem of Letwin, Reis and Rothvoss \cite[Theorems 1.6 and 4.2]{LRR}.

\subsection{Outline of the proof}

Put $m=n+1$ and let $\Lambda$ be the projection of $\Z^n$ onto $v^\perp$. For a $j$-dimensional section $L$ of $\Lambda$, let $T(L)$ denote the minimum of $\covol(B)^{1/\rk B}$ over nonzero sublattices $B$ of its dual. The main estimate is
\begin{equation}\label{eq:preview}
      T(L)< \sqrt{20\ee/\pi}\,\frac{m^{3/2}\sqrt{m-j}}{j}.
\end{equation}
The product of these bounds for $1\le j\le n-1$ already gives the leading term $n\log n$ in the logarithm. A second estimate near $j=n-1$ absorbs the remaining factors in the sum over subsets.

Section~\ref{sec:geometry} explains this product and its link with $H(v)$. Section~\ref{sec:fourier} gives a Fourier argument that settles the small dimensions independently of \cite{LRR}. The difficulty in \eqref{eq:preview} is to round many coordinates at once. A direct union bound incurs a factor of order $\sqrt{\log n}$. We fix the coordinates concentrated in a low-dimensional space and let the others vary. Sections~\ref{sec:gram} and~\ref{sec:fiber} give a lower bound for the measure of the resulting set of admissible phases. In Section~\ref{sec:round} we integrate the error for each free coordinate while retaining its squared projection length. The sum over the free coordinates is at most $j$. This leads to a single choice of parameters for all ranks. Section~\ref{sec:end} completes the proof and illustrates the bounds.

\section{Lattice sections and subset gcds}\label{sec:geometry}

Throughout, $v$ is a primitive first counterexample, $m=n+1$, $d=n-1$ and $\delta=1/m$. All Euclidean structures are induced from the standard one on $\R^n$. The covolume of a lattice is taken in its linear span. The zero lattice has covolume one.

Let $\Pi$ be orthogonal projection onto $v^\perp$. Extending $v$ to an integral basis of $\Z^n$ and projecting the other basis vectors shows that $\Lambda=\Pi\Z^n$ is a lattice of rank $d$ and
\begin{equation}\label{eq:covol}
                      \covol(\Lambda)=\|v\|_2^{-1}.
\end{equation}
By a \emph{section} we mean $L=\Lambda\cap E$, where $E\subseteq v^\perp$ is spanned by vectors of $\Lambda$. Write $j=\dim E$ and $F=E\oplus\R v$. Both spaces are rational, since the matrix of $\Pi$ is rational.

\subsection{Separation and rounding}

The following form of the separation lemma allows us to specify only some of the coordinates. We recall the proof for clarity.

\begin{lemma}[Separation {\cite[Lemma 3.3]{GK}, \cite[Lemma 3.3]{All}}]\label{lem:separate}
Suppose $1\le j\le d$. Let $I\subseteq[n]$ be nonempty, with $f=|I|$ and with the restrictions of its coordinate functionals to $F$ of rank $r$. There is $y\in F$ with
\[
       \dd{y_i}\ge\frac{1}{f-r+2}\ge\frac{1}{m-j}\qquad (i\in I).
\]
\end{lemma}

\begin{proof}
The other $n-f$ coordinates complete the rank to $j+1$, so $f-r+1\le n-j<n$. The projection onto the coordinates of $I$ maps $F$ onto a rational space of dimension $r$ in $\R^f$. No coordinate vanishes identically there, since $v\in F$.

If the dimension is at least two, choose two distinct lines spanned by coordinate functionals whose angle is minimal among distinct such lines in the dual space. Choose signs of the corresponding forms $a,b$ so that their angle is at most $\pi/2$. The line of $a+b$ is different from every coordinate line, since it is strictly inside the chosen angle. On the kernel of $a+b$ no coordinate therefore vanishes identically. Two coordinates agree up to sign, so deleting one is injective on the kernel. This operation lowers both the dimension and the number of coordinates by one and preserves rationality.

Iteration gives a rational line with $f-r+1$ nonzero coordinates. Take an integer generator, pass to absolute values and discard repetitions. The smaller cases of \eqref{eq:lrc} give the stated separation on the line. Restoring the deleted coordinates and lifting to $F$ proves the lemma.
\end{proof}

The margin available for rounding is
\begin{equation}\label{eq:margin}
               \eta_j=\frac1{m-j}-\delta=\frac{j}{m(m-j)} .
\end{equation}
Indeed, write $y=x+tv$ with $x\in E$. For $Y=\Pi z\in L$, $z\in\Z^n$, we have
\begin{equation}\label{eq:orbit}
            y+(Y-x)\equiv
            \left(t-\frac{\ip{z}{v}}{\|v\|_2^2}\right)v\pmod{\Z^n}.
\end{equation}
Consequently \emph{every} choice of $Y\in L$ must leave at least one coordinate of $y+(Y-x)$ at distance less than $\delta$ from an integer. When all the coordinates of $y$ are separated by $\delta+\eta_j$, an error of at most $\eta_j$ in every coordinate would contradict this fact.

\subsection{A product over ranks}

For a section $L$ of positive rank let $L^*$ be its dual in $E$ and define
\begin{equation}\label{eq:T}
               T(L)=\min_{0\ne B\subseteq L^*}
                            \covol(B)^{1/\rk B},
\end{equation}
where $B$ ranges over sublattices of all positive ranks. At a fixed rank the covolumes are norms of nonzero vectors in an exterior power of $L^*$, a discrete lattice. The minimum exists and every minimizer is primitive in $L^*$, since saturation would otherwise decrease its covolume.

\begin{lemma}\label{lem:descent}
Suppose $b_1\ge\cdots\ge b_d>0$ and $T(L)\le b_j$ for every section of rank $j\ge1$. With $P_k(b)=\prod_{j=1}^k b_j$ and $P_0(b)=1$, every section of rank $k$ satisfies
\[
                     \covol(L)^{-1}\le P_k(b).
\]
\end{lemma}

\begin{proof}
For a minimizer $B$ of rank $h$ in \eqref{eq:T} put $E'=E\cap B^\perp$ and $L'=L\cap E'$. We claim that $L'$ is a section of rank $j-h$ and
\begin{equation}\label{eq:drop}
                 \covol(L')=\covol(L)\covol(B).
\end{equation}
Extend a basis of $B$ to a basis of $L^*$. In its dual basis in $L$, the last $j-h$ vectors form a basis of $L'$. Thus $E'$ is spanned by vectors of $\Lambda$ and $L'=\Lambda\cap E'$. Projecting the last $j-h$ vectors of the basis of $L^*$ onto $E'$ gives the dual basis of $L'$. Factoring the volume of the basis of $L^*$ gives $\covol(L^*)=\covol(B)\covol((L')^*)$, as required.

The factor in \eqref{eq:drop} is $T(L)^h\le b_j^h\le b_{j-h+1}\cdots b_j$. Descend to rank zero and multiply. This also covers a drop directly from rank $j$ to zero.
\end{proof}

\subsection{The section for a subset}

For nonempty $S\subseteq[n]$ let $v_S$ agree with $v$ on $S$ and vanish elsewhere. Let $O=[n]\setminus S$ and put
\[
        E_S=\spanR\{\Pi e_i:i\in O\},\qquad L_S=\Lambda\cap E_S ,
\]
where $e_i$ denotes a standard basis vector.

\begin{lemma}\label{lem:index}
The rank of $L_S$ is $n-|S|$, and
\begin{equation}\label{eq:index}
                   \covol(L_S)=\frac{\|v_S\|_2}{g_S\|v\|_2}.
\end{equation}
\end{lemma}

\begin{proof}
The indicated projections are independent since no nonzero multiple of $v$ is supported on $O$. They generate a lattice $L_0$ in $E_S$ whose Gram matrix is the identity minus the outer product $(v_i v_l/\|v\|_2^2)_{i,l\in O}$. Hence $\covol(L_0)=\|v_S\|_2/\|v\|_2$.

Now $\Pi z\in E_S$ precisely when $z$ lies in the sum of $\R v_S$ and the coordinate space on $O$. The integral points of this space have basis $v_S/g_S$ and $e_i$, $i\in O$. Thus $L_S=L_0+\Z u$ with $u=\Pi(v_S/g_S)$ and
\[
                        g_S u=-\sum_{i\in O}v_i\Pi e_i .
\]
The order of $u$ modulo $L_0$ is the least positive $h$ with $g_S\mid h v_i$ for all $i\in O$. It is $g_S$ by primitivity of $v$. Dividing the covolume by this index gives \eqref{eq:index}. For $O=\varnothing$ both lattices are zero and $g_S=1$.
\end{proof}

\begin{proposition}\label{prop:sum}
Under the hypotheses of Lemma~\ref{lem:descent}, for $1\le s\le n$ one has
\begin{equation}\label{eq:slice}
 \sum_{|S|=s}g_S\le \binom ns\sqrt{s/n}\,P_{n-s}(b).
\end{equation}
In particular
\begin{equation}\label{eq:sum}
                   H(v)\le\sqrt n\,P_d(b)\exp(n/b_d).
\end{equation}
If, for some $1\le r\le d$, we have $T(L)\le b_j/2$ at the last $r$ ranks $d-r+1\le j\le d$, then
\begin{equation}\label{eq:savings}
                 H(v)\le 2^{-r}\sqrt n\,P_d(b)\exp(2n/b_d).
\end{equation}
\end{proposition}

\begin{proof}
The two lemmas give $g_S\le P_{n-s}(b)\|v_S\|_2/\|v\|_2$. The squares of the norm ratios sum to $\binom{n-1}{s-1}$ since each index occurs that many times. Cauchy--Schwarz gives \eqref{eq:slice}.

For \eqref{eq:savings} apply \eqref{eq:slice} to the decreasing sequence obtained by halving the last $r$ terms. Its full product is $2^{-r}P_d(b)$, and each of the $s-1$ factors omitted from this product is at least $b_d/2$. Using $\binom ns\le n^s/s!$ and $\sqrt s\le s$, we obtain
\[
      H(v)\le 2^{-r}\sqrt n\,P_d(b)
              \sum_{s=1}^n\frac{(2n/b_d)^{s-1}}{(s-1)!}.
\]
Without any halving each omitted factor is at least $b_d$, which gives \eqref{eq:sum}.
\end{proof}
\section{A Fourier bound}\label{sec:fourier}

We first give an estimate that uses only the separation lemma and Fourier analysis on the torus. It is particularly useful in small dimensions and at low ranks.

\begin{proposition}\label{prop:fourier}
For every section of rank $1\le j\le d$,
\begin{equation}\label{eq:fourier}
             T(L)\le F_j:=\frac{\sqrt j}{2\eta_j}
                         =\frac{m(m-j)}{2\sqrt j}.
\end{equation}
In fact $L^*$ contains a nonzero vector of norm at most $F_j$.
\end{proposition}

\begin{proof}
Put $\eta=\eta_j$. By Lemma~\ref{lem:separate} with $I=[n]$, take $y\in F$ with $\dd{y_i}\ge\delta+\eta$ for all $i$. The distance in the maximum norm on $\T^n$ from $y$ to the orbit $\{tv:t\in\T\}$ is strictly greater than $\eta$. Indeed, the distance is attained by compactness, and a point at distance at most $\eta$ would satisfy \eqref{eq:lrc}.

Use probability Haar measure on each torus. On $[-1/2,1/2]$ define $\psi(s)=\cos(\pi s/\eta)$ for $|s|\le\eta/2$, and set it to zero elsewhere. Define
\[
          \phi(z)=\prod_{i=1}^n\psi(z_i),\qquad
          f(z)=\left(\int_{\T}|\phi(z+tv)|^2\,dt\right)^{1/2}.
\]
Both functions are Lipschitz and $\|f\|_{L^2}=\|\phi\|_{L^2}>0$. The support of $f$ lies in the sum of the orbit and the closed cube of radius $\eta/2$. Consequently this support and its translate by $y$ are disjoint. The same holds for the supports of the weak derivatives, which are contained in the support of $f$.

For a unit vector $u\in\R^n$, apply the reverse triangle inequality in $L^2(\T)$ to $f(z+hu)-f(z)$. Square, integrate in $z$, divide by $h^2$ and let $h\to0$. Translation invariance gives
\begin{equation}\label{eq:derivative}
    \|\partial_u f\|_{L^2}^2\le\|\partial_u\phi\|_{L^2}^2
             =(\pi/\eta)^2\|f\|_{L^2}^2.
\end{equation}
The equality follows from $\int\psi\psi'=0$ and $\int|\psi'|^2=(\pi/\eta)^2\int|\psi|^2$. The cutoff has zero boundary values, so its weak derivative has no boundary masses.

For $a\in\Z^n$ write $\widehat f(a)$ for the Fourier coefficient with character $\exp(2\pi\mathrm i\ip{a}{z})$. By Parseval and the disjointness of the supports,
\[
           p_a=\frac{|\widehat f(a)|^2}{\|f\|_{L^2}^2}
                      \big(1-\cos(2\pi\ip{a}{y})\big)
\]
defines a probability distribution. Invariance of $f$ along the orbit implies $a\perp v$ whenever $p_a>0$. Also $\proj_E a\ne0$, since $y\in E+\R v$ and $\ip{a}{y}\notin\Z$. For $\Pi z\in L$ with $z\in\Z^n$ we have $\ip{\proj_E a}{\Pi z}=\ip{a}{z}\in\Z$. Hence $\proj_E a\in L^*\setminus\{0\}$.

Applying the same Parseval identity to $\partial_u f$ and its translate gives
\[
    4\pi^2\sum_a p_a\ip{a}{u}^2
       =\frac{\|\partial_u f\|_{L^2}^2}{\|f\|_{L^2}^2}
       \le(\pi/\eta)^2 .
\]
Summing over an orthonormal basis of $E$ shows that the mean square norm of $\proj_E a$ is at most $j/(4\eta^2)$. A nonzero dual vector of at most this squared norm generates a rank-one sublattice, proving \eqref{eq:fourier}.
\end{proof}

\begin{corollary}\label{cor:small}
For every $n\ge2$,
\begin{equation}\label{eq:small}
 H(v)\le n^{3/2}\sqrt{d!}\left(\frac m2\right)^d
                       \exp\left(\frac{n\sqrt d}{m}\right).
\end{equation}
For $2\le n\le63$ this is less than $((27/4)n)^d$.
\end{corollary}

\begin{proof}
The $F_j$ decrease, $F_d=m/\sqrt d$, and $\prod_{j=1}^d F_j=n\sqrt{d!}(m/2)^d$. Apply \eqref{eq:sum}. The arithmetic-geometric mean inequality gives $d!\le(n/2)^d$, so
\[
 \frac{H(v)^{1/d}}{(27/4)n}
 \le \underbrace{\frac{2(n+1)}{27\sqrt{2n}}}_{f_1(n)}
     \underbrace{n^{3/(2(n-1))}}_{f_2(n)}
     \underbrace{\exp\left(\frac{n}{(n+1)\sqrt{n-1}}\right)}_{f_3(n)}.
\]
For $n\ge2$ the first factor increases and the other two decrease. For the middle factor use $\log n>(n-1)/n$, and for the last use $2(n-1)<n(n+1)$. For $2\le n\le8$ we have $f_1\le1/6$, $f_2<3$ and $f_3<2$. For $9\le n\le63$ they are less than $3/7$, $31/20$ and $3/2$. The product of the latter bounds is $279/280$. These endpoint comparisons follow by squaring for $f_1$, using $9^3<(31/20)^{16}$ for $f_2$, and using $\ee^{2/3}<2$ and $\ee^{1/\sqrt8}<3/2$ for $f_3$.
\end{proof}

Since $27/4<A$, this proves Theorem~\ref{th:main} up to $n=63$. We will use the elementary inequalities $2.7182<\ee<2.7183$, $3.1415<\pi<3.1416$ and $2/3<\log 2<7/10$. For example, the first two follow by summing the first twelve terms of the series for $\ee$ and $6\arcsin(1/2)$ and bounding the tails geometrically. The last follows from $\ee^2<8$ and $\ee^7>2^{10}$.
\section{A determinant bound for avoiding events}\label{sec:gram}

We need a lower bound for the probability of avoiding events associated with linear forms on a torus. The relevant independence holds for each linearly independent subfamily. We first work on an arbitrary probability space.

\begin{proposition}\label{prop:gram}
Let $a_1,\ldots,a_N$ be pairwise nonparallel unit vectors in a real Euclidean space. Let $A_i$ be events with $p_i=\PP(A_i)$. For every $S\subseteq[N]$ such that $(a_i)_{i\in S}$ is linearly independent, assume that $(A_i)_{i\in S}$ are jointly independent. Put
\[
 R_0=\sum_i p_i a_i a_i^{\mathsf T},\qquad \mu=\tr R_0,\qquad
 Q=\sum_{i<l}p_i p_l\ip{a_i}{a_l}^2 .
\]
Then
\begin{equation}\label{eq:gram}
             \PP\Big(\bigcap_i A_i^c\Big)
               \ge\det(\Id-R_0)-Q\cosh\mu .
\end{equation}
\end{proposition}

\begin{proof}
For a positive semidefinite operator $D$ write $e_k(D)$ for the $k$th elementary symmetric function of its eigenvalues, with $e_0=1$, and put $E_+(D)=\sum_{k\ge0}e_{2k}(D)$. Let $D_{il}$ denote the compression of $D$ to $\spanR(a_i,a_l)^\perp$. All sums of elementary symmetric functions terminate at the dimension of the space.

Let $Y$ be the random set of indices for which $A_i$ occurs and define $D=\sum_{i\in Y}a_i a_i^{\mathsf T}$. By Cauchy--Binet, $e_k(D)$ is the sum of the Gram determinants of all $k$-element subfamilies indexed by $Y$. Dependent families have zero Gram determinant. For each of the others the probability that all its indices lie in $Y$ is the product of the corresponding $p_i$. A second application of Cauchy--Binet, with columns $\sqrt{p_i}\,a_i$, gives
\begin{equation}\label{eq:grammean}
              \E\, e_k(D)=e_k(R_0),\qquad
              \E\det(\Id-D)=\det(\Id-R_0).
\end{equation}

We claim the pointwise inequality
\begin{equation}\label{eq:point}
       \det(\Id-D)\le \ind_{\{Y=\varnothing\}}
           +\sum_{\substack{i<l\\ i,l\in Y}}
                    \ip{a_i}{a_l}^2 E_+(D_{il}).
\end{equation}
For $Y=\varnothing$ there is equality. Otherwise let $d_1\ge d_2\ge\cdots\ge0$ be the eigenvalues of $D$, padded with zeros if necessary. Testing on an active unit vector gives $d_1\ge1$. If $d_2\le1$ the determinant is nonpositive.

Suppose $d_2>1$. The Gram matrix $G$ of the active vectors has diagonal one and the same positive eigenvalues as $D$. Hence
\begin{equation}\label{eq:twoeigs}
 \begin{aligned}
 (d_1-1)(d_2-1)
   &\le \tfrac12\big((d_1-1)^2+(d_2-1)^2\big)\\
   &\le \tfrac12\|G-\Id\|_{\mathrm F}^2
    =\sum_{\substack{i<l\\ i,l\in Y}}\ip{a_i}{a_l}^2 ,
 \end{aligned}
\end{equation}
where $\|\cdot\|_{\mathrm F}$ is the Frobenius norm. If $\prod_{k\ge3}(1-d_k)$ is negative then \eqref{eq:point} holds at once. Otherwise this remaining product is at most the sum of the even-degree terms in its expansion. By interlacing, the $k$th largest eigenvalue of any $D_{il}$ is at least $d_{k+2}$. The even-degree sum has nonnegative coefficients in the eigenvalues, so it is at most $E_+(D_{il})$ for each active pair. Multiply \eqref{eq:twoeigs} by the nonnegative remaining product, then bound that product separately for each pair to obtain \eqref{eq:point}.

To take expectations, observe that
\begin{equation}\label{eq:compress}
 \E\big[\ind_{\{i,l\in Y\}}E_+(D_{il})\big]
                          =p_i p_l E_+((R_0)_{il}).
\end{equation}
Indeed, write $b_h$ for the orthogonal projection of $a_h$ onto $\spanR(a_i,a_l)^\perp$, without rescaling. A nonzero Gram term indexed by $S$ in the compression has $i,l\notin S$. Projecting a putative relation shows that $(a_h)_{h\in S}$ together with $a_i,a_l$ are independent. Its contribution on the left is therefore
\[
  p_i p_l\left(\prod_{h\in S}p_h\right)
  \det\big(\ip{b_h}{b_k}\big)_{h,k\in S}.
\]
This holds also for $S=\varnothing$, by independence of the pair. Summing over even $|S|$ proves \eqref{eq:compress}. Finally $e_k((R_0)_{il})\le\mu^k/k!$ by the trace bound. Taking expectations in \eqref{eq:point} and using \eqref{eq:grammean} and \eqref{eq:compress} proves \eqref{eq:gram}.
\end{proof}

\begin{remark}\label{rem:sign}
The sign on the left of \eqref{eq:point} is essential. Take four orthonormal bases in $\R^3$ with no two vectors parallel and activate all twelve vectors. Then $D=4\Id$ and $\det(\Id-D)=-27$. Each compression is one-dimensional, so $E_+(D_{il})=1$. The right side of \eqref{eq:point} is $(\tr(D^2)-12)/2=18$. Taking the absolute value of the determinant would give a false inequality.
\end{remark}

\section{Separation on a translate of a subtorus}\label{sec:fiber}

\subsection{A change of coordinates}

We use a one-sided version of the normalization underlying radial isotropic position. The log-determinant argument is related to the variational method of Barthe \cite{Barthe}, as presented in \cite[Section 2 and Appendix A]{AKS}. We include a proof because we need an operator upper bound under rank inequalities, with no general position assumption.

\begin{lemma}\label{lem:normalize}
Let $(b_i)$ be a nonempty finite family of nonzero vectors in a Euclidean space. Suppose $D_*>0$ and for every subset $S$ of the index set,
\begin{equation}\label{eq:density}
                    |S|\le D_*\dim\spanR\{b_i:i\in S\}.
\end{equation}
For every $D_0>D_*$ there is an invertible linear map followed by positive rescalings of individual vectors that produces unit vectors $a_i$ with
\[
                        \sum_i a_i a_i^{\mathsf T}\preceq D_0\Id .
\]
Here $\preceq$ denotes the order on self-adjoint operators given by positive semidefiniteness.
\end{lemma}

\begin{proof}
For a real tuple $t=(t_i)$ put
\[
      S(t)=\Id+\sum_i \ee^{t_i} b_i b_i^{\mathsf T},\qquad
      \Phi(t)=\log\det S(t)-D_0^{-1}\sum_i t_i .
\]
Let $c_0$ be the least logarithm of a positive Gram determinant of a subfamily, allowing the empty determinant $1$. Cauchy--Binet gives
$\log\det S(t)\ge c_0+\sum_{i\in J}t_i$ for every independent set $J$.

Process the indices with $t_i>0$ in decreasing order, keeping an index when it increases the span. For each $s>0$ the indices kept with $t_i\ge s$ form a basis for the vectors above that level, including ties. By \eqref{eq:density} their number is at least $D_*^{-1}|\{i:t_i\ge s\}|$. Integrating over $s>0$ gives, with $x_+=\max(x,0)$,
\[
     \Phi(t)\ge c_0+(D_*^{-1}-D_0^{-1})\sum_i(t_i)_+
                         +D_0^{-1}\sum_i(-t_i)_+ .
\]
Thus $\Phi$ tends to infinity as $\|t\|_2\to\infty$ and has a minimum. At a minimizer, writing $S=S(t)$, differentiation gives
$\ee^{t_i} b_i^{\mathsf T}S^{-1}b_i=1/D_0$.
Set $a_i=\sqrt{D_0\ee^{t_i}}\,S^{-1/2}b_i$. These vectors are unit vectors and the sum of their outer products is $D_0(\Id-S^{-1})$.
\end{proof}

\subsection{Choosing the fixed coordinates}

Return to $E,F,L$ of Section~\ref{sec:geometry}, with $1\le j\le d$. Write
\[
              \lambda_i=\|\proj_E e_i\|_2^2,\qquad
              0\le\lambda_i\le1,\qquad \sum_i\lambda_i=j .
\]
Let $r(B)$ be the rank of the coordinate forms indexed by $B$ on $F$. For a real $K>0$ choose $I\subseteq[n]$ maximizing
\[
                         |I|-(n/K)r(I),
\]
taking $I=\varnothing$ if the maximum is zero. If the maximum is positive, $r(I)<K|I|/n\le K$. Thus $r(I)<K$ in either case. Put
\[
           J=[n]\setminus I,\qquad
           F_0=\{y\in F:y_i=0\text{ for all }i\in I\}.
\]
Comparison with $I\cup B$ gives, for every $B\subseteq J$,
\begin{equation}\label{eq:rank}
    |B|\le(n/K)\big(r(I\cup B)-r(I)\big)
        =(n/K)\dim\spanR\{e_i^*|_{F_0}:i\in B\},
\end{equation}
where $e_i^*$ is the $i$th coordinate functional. The rank identity follows by restricting to the common kernel of the forms in $I$, which kills exactly their span in $F^*$. In particular every form on $J$ is nonzero on $F_0$. If $J$ is nonempty then $K\le n$. The operator
$\sum_{i\in I}(\proj_E e_i)(\proj_E e_i)^{\mathsf T}$ is at most the identity on $E$ and has rank at most $r(I)$ since $E\subset F$. Taking traces gives
\begin{equation}\label{eq:trace}
                       \sum_{i\in I}\lambda_i\le r(I)<K.
\end{equation}

Choose $y_0\in F$ with the coordinates of $I$ separated by at least $\delta+\eta_j$, using Lemma~\ref{lem:separate}. When $I$ is empty take $y_0=0$. Since $F_0$ is rational, its image modulo $\Z^n$ is a compact connected subtorus. Give its translate by $y_0$ the translated probability Haar measure $\nu$. We call this translate the fiber. Its coordinates on $I$ are fixed. Every coordinate on $J$ is uniform on $\T$.

\begin{proposition}\label{prop:fiber}
Let $\beta>0$ and $c=2(1+\beta)<K$. The set
\[
         G=\{y\text{ on the fiber}:\dd{y_i}>(1+\beta)/m\text{ for }i\in J\}
\]
satisfies
\begin{equation}\label{eq:P}
             \nu(G)\ge P(K,c):=(1-c/K)^K-\frac{c^2}{2K}\cosh c .
\end{equation}
\end{proposition}

\begin{proof}
If $J$ is empty then $\nu(G)=1$. Otherwise $c<K\le n<m$. Identify the forms $e_i^*|_{F_0}$ for $i\in J$ with vectors in $F_0$. Apply Lemma~\ref{lem:normalize} using \eqref{eq:rank} and any $D_0>n/K$ close enough to $n/K$ that $\alpha=cD_0/n<1$. The transformation preserves linear independence and parallelism.

Group the original forms on $J$ by their lines. Each is integral on $F_0\cap\Z^n$ and hence defines a character on $F_0/(F_0\cap\Z^n)$. Forms in a group are integer multiples of a primitive character on that line. For a group $h$ of size $s_h$, the event that at least one of its coordinates fails the strict test depends only on this character, with fixed shifts contributed by $y_0$. Its probability $p_h$ is at most $s_h c/m$ by the union bound. Independent directions give jointly uniform primitive characters. Indeed, the associated homomorphism to a product of circles has surjective differential, so its image is an open subgroup of a connected torus and is the whole torus. Its pushforward of Haar measure is Haar measure. This proves joint independence for every independent subfamily of transformed directions. The transformation is used only to estimate the operator, and does not change the characters.

Take one transformed unit vector per group in Proposition~\ref{prop:gram}. Unit vectors within each group have identical outer products. With the notation of that proposition,
\[
       \mu\le c,\qquad R_0\preceq(cD_0/m)\Id\preceq\alpha\Id,\qquad
       2Q\le\tr(R_0^2)\le\alpha c .
\]
Concavity gives $\log(1-x)\ge(x/\alpha)\log(1-\alpha)$ on $[0,\alpha]$. Applying it to the eigenvalues yields $\det(\Id-R_0)\ge(1-\alpha)^{c/\alpha}$. We obtain
\[
           \nu(G)\ge(1-\alpha)^{c/\alpha}-(\alpha c/2)\cosh c .
\]
Let $D_0\downarrow n/K$ in this scalar inequality. The set $G$ is unchanged throughout and there is no need to take a limit of the linear transformations.
\end{proof}
\section{Rounding to a common time}\label{sec:round}

\subsection{The rounding theorem and its scale}

We use the following theorem of Letwin, Reis and Rothvoss. A lattice is called weakly stable if every nonzero sublattice has covolume at least one.

\begin{theorem}[{\cite[Theorems 1.6 and 4.2]{LRR}}]\label{th:lrr}
If $\Gamma$ is a full-rank lattice in a Euclidean space and $\Gamma^*$ is weakly stable, then for every $x$ in that space there is a random $Y\in\Gamma$ with $\E Y=x$ and
\[
        \E\exp\ip{u}{Y-x}
              \le\exp\left(\frac{\sigma^2\|u\|_2^2}{2}\right)
                 \quad\text{for every }u,\qquad \sigma^2=2\ee/\pi .
\]
\end{theorem}

Write $T=T(L)$ and $\tau=2\sigma^2=4\ee/\pi$. We apply the theorem in $E$ to $\Gamma=TL$. Indeed, $(TL)^*=T^{-1}L^*$ and a rank-$h$ sublattice $B$ of $L^*$ satisfies $\covol(T^{-1}B)=T^{-h}\covol(B)\ge1$. Rounding $Tx$ and dividing by $T$ gives, for any $x\in E$, a random $Y\in L$ such that $X=Y-x$ satisfies
\begin{equation}\label{eq:tail}
      \PP(\pm X_i\ge s)\le
              \exp\left(-\frac{T^2s^2}{\tau\lambda_i}\right)
                  \qquad(s>0,\ \lambda_i>0).
\end{equation}
This holds separately for each sign, by applying the exponential moment bound in the direction $\pm\proj_E e_i$ and optimizing the positive scalar multiplier. When $\lambda_i=0$ we have $X_i=0$.

For $z\ge1$ and $0<\lambda\le1$ we will use
\begin{equation}\label{eq:lambda}
                  \ee^{-z/\lambda}\le\lambda\ee^{-z},
\end{equation}
which follows from $\log(1/\lambda)\le1/\lambda-1$. As a first consequence, choose all coordinates separated by $\delta+\eta_j$ as in Lemma~\ref{lem:separate}. If $T^2\eta_j^2/\tau\ge\log(2n)>1$, the probability of an error of magnitude at least $\eta_j$ in some coordinate is at most $2\sum_i\lambda_i/(2n)=j/n<1$. This contradicts \eqref{eq:orbit}. Thus
\begin{equation}\label{eq:direct}
               T(L)<D_j:=\sqrt{\tau\log(2n)}\,\frac{m(m-j)}j .
\end{equation}
We will use \eqref{eq:direct} only near the upper end of the range of ranks.

\subsection{Integrating the free coordinates}

Use the fiber of Section~\ref{sec:fiber}. Introduce the dimensionless quantities
\[
         t=\frac jm,\qquad u=\frac{t}{1-t}=\frac{j}{m-j},
         \qquad x_*=\frac{T^2}{\tau m^2},\qquad
         z=\frac{T^2\eta_j^2}{\tau}=x_*u^2 .
\]
The following inequality is the point at which the rank of the section enters the estimate for the free coordinates.

\begin{lemma}\label{lem:risk}
Let $c=2(1+\beta)<K$ with $\beta>0$ and $P=P(K,c)>0$. If $z\ge1$, then
\begin{equation}\label{eq:risk}
            1\le R+\frac UP,\qquad
            R=2K\ee^{-z},\qquad
            U=\frac{t}{\beta x_*}\exp(-x_*\beta^2).
\end{equation}
\end{lemma}

\begin{proof}
Fix a point of $G$ and any lift $y=x+sv\in y_0+F_0\subseteq F$, with $x\in E$. Round $x$ as above. Failure at a coordinate in $I$ requires an error of magnitude at least $\eta_j$. By \eqref{eq:tail}, \eqref{eq:lambda} and \eqref{eq:trace}, the probability of at least one such failure is at most $2\ee^{-z}\sum_{i\in I}\lambda_i\le R$.

Write $a=(1+\beta)/m$ and $h=T^2/\tau$. For $i\in J$ let $s_i$ be the fractional part of $y_i$. We have $a<s_i<1-a$. Failure modulo one implies that $s_i+X_i$ leaves the real interval $[\delta,1-\delta]$. This remains a necessary condition even if the displacement crosses several integer translates. For $\lambda_i>0$ its probability is therefore at most
\[
   f_i(s_i)=\exp\left(-\frac{h(s_i-\delta)^2}{\lambda_i}\right)
             +\exp\left(-\frac{h(1-\delta-s_i)^2}{\lambda_i}\right).
\]
Set $f_i=0$ when $\lambda_i=0$. Since every outcome must fail at some coordinate by \eqref{eq:orbit}, the union bound gives the pointwise inequality
\[
                      1\le R+\sum_{i\in J} f_i(s_i) \qquad(y\in G).
\]
Its right side depends only on the phases. In particular we need no measurable choice of rounding laws as $y$ varies.

If $R\ge1$ there is nothing to prove. Otherwise integrate over $G$ with respect to the original measure $\nu$. We do not assume uniform marginals after conditioning on $G$. For each summand enlarge the integration domain to $\{a<s_i<1-a\}$. The coordinate is uniform on the full fiber, and for $\lambda_i>0$ this gives
\begin{equation}\label{eq:mills}
 \begin{aligned}
 \int_G f_i(s_i)\,d\nu
    &\le 2\int_{\beta/m}^\infty \exp(-h w^2/\lambda_i)\,dw\\
    &\le \frac{m\lambda_i}{h\beta}\exp(-h\beta^2/(m^2\lambda_i))
     \le \frac{\lambda_i}{m\beta x_*}\exp(-x_*\beta^2).
 \end{aligned}
\end{equation}
For the second inequality multiply the integrand by $mw/\beta\ge1$ and integrate. The final bound on the integral holds for $\lambda_i=0$ as well. Retaining the factor $\lambda_i$ outside the exponential gives
\[
        (1-R)P\le (1-R)\nu(G)\le
          \frac{\exp(-x_*\beta^2)}{m\beta x_*}\sum_{i\in J}\lambda_i
          \le U ,
\]
since $\sum_{i\in J}\lambda_i\le j$. This proves \eqref{eq:risk}, including the case $J=\varnothing$.
\end{proof}

\subsection{One choice of parameters for all ranks}

\begin{proposition}\label{prop:local}
For every section of rank $1\le j\le d$,
\begin{equation}\label{eq:B}
          T(L)<B_j:=C\,\frac{m^{3/2}\sqrt{m-j}}j,
                        \qquad C=\sqrt{5\tau}=\sqrt{20\ee/\pi}.
\end{equation}
\end{proposition}

\begin{proof}
Suppose $T\ge B_j$. Then
\begin{equation}\label{eq:xz}
           z\ge5(1+u),\qquad x_*\ge 5(1+u)/u^2 .
\end{equation}
We bound the two terms in \eqref{eq:risk} in proportion to $1-t$ and $t$. Take
\begin{equation}\label{eq:choice}
       \beta=\frac{2u}3,\qquad c=2(1+\beta),\qquad
       K=64(1+\beta)^2\ee^{4\beta}=16c^2\ee^{2(c-2)}.
\end{equation}
Here $K$ is real. If $K>n$, \eqref{eq:rank} forces $J=\varnothing$ and the estimates still hold.

First, $c/K\le1/32$ and $c^2/(2(K-c))\le1/31$. Since
$\log(1-y)\ge-y-y^2/(2(1-y))$ for $0\le y<1$, we obtain
\[
            \ee^c(1-c/K)^K\ge\exp\left(-\frac{c^2}{2(K-c)}\right)
                                   \ge 1-\frac1{31}.
\]
The correction in \eqref{eq:P} satisfies
\[
   \frac{\ee^c c^2}{2K}\cosh c
        =\frac{\ee^4+\ee^{-4\beta}}{64}<\frac78 ,
\]
using $\ee^4<55$. Hence
\begin{equation}\label{eq:mass}
               \ee^c P>1-\frac1{31}-\frac78=\frac{23}{248}>\frac1{11}.
\end{equation}
Next, $(1+\beta)^2\le\ee^{2\beta}$, $\ee^5>147$ and $1+u\le\ee^u$ give
\[
             R\le128\ee^{6\beta-5(1+u)}
                =128\ee^{-5-u}<\frac{7}{8(1+u)}=\frac78(1-t).
\]
Finally $\beta x_*\ge10/(3t)$ and $x_*\beta^2\ge20(1+u)/9$. By \eqref{eq:mass},
\[
          \frac UP<\frac{33}{10}t^2\exp(-2/9-8u/9).
\]
Since
\[
       t\ee^{-8u/9}\le\frac{u}{(1+u)(1+8u/9)}
                      \le\frac{9u}{8(1+u)^2}\le\frac9{32},
\]
using $\ee^{-2/9}<9/11$ gives $U/P<(243/320)t$. Consequently
\[
           R+U/P<\frac78-\frac{37}{320}t<1,
\]
contradicting \eqref{eq:risk}.
\end{proof}
\section{The bound for the sum of gcds}\label{sec:end}

\subsection{Combining the two rounding estimates}

\begin{proof}[Proof of Theorem~\ref{th:main}]
By Corollary~\ref{cor:small} it remains to consider $n\ge64$. The sequence $B_j$ of \eqref{eq:B} decreases with $j$. Its product is
\begin{equation}\label{eq:product}
            P_d(B)=(C m^{3/2})^d\frac{\sqrt{n!}}{d!}
                     =\sqrt n\,\frac{(C m^{3/2})^d}{\sqrt{d!}} .
\end{equation}
Using $d!\ge(d/\ee)^d$ and $A=C\sqrt{\ee}$ gives
\begin{equation}\label{eq:product2}
             P_d(B)\le\sqrt n\,(An)^d
                  \left(\frac{m^3}{n^2d}\right)^{d/2}
                  <\ee^2\sqrt n\,(An)^d .
\end{equation}
Indeed, $m^3/(n^2d)=(1+1/n)^3(1+1/d)$, so the logarithm of the last factor is at most $3d/(2n)+1/2<2$. Together with \eqref{eq:sum}, this already gives the claimed leading term in the logarithm of the bound.

For the explicit constant, take $r=\ceil{7\sqrt n/4}$. Since $\sqrt n\ge8$, we have $r+1\le 2\sqrt n\le n$. For $d-r+1\le j\le d$ we have $m-j\le r+1$. Comparing \eqref{eq:direct} with \eqref{eq:B}, we find
\[
           \frac{D_j^2}{B_j^2}
             =\frac{\log(2n)(m-j)}{5m}
             \le\frac{(5\sqrt n/8)\,2\sqrt n}{5m}<\frac14 .
\]
Here $\log(2n)/\sqrt n$ is decreasing for $n\ge64$ and $\log128<5$. We can therefore halve the last $r$ factors as in \eqref{eq:savings}. From $B_d=C m^{3/2}\sqrt2/d$ and $C>4$ we have $2n/B_d<\sqrt n/(2\sqrt2)<(3/8)\sqrt n$. This yields
\[
                H(v)< (An)^d
                      \exp\left(\log n+2+\tfrac38\sqrt n-r\log 2\right).
\]
Finally $\log n\le(21/40)\sqrt n$, by monotonicity of $\log n/\sqrt n$ and $\log64<4.2$, and $2\le\sqrt n/4$. The exponent is less than
\[
             \left(\frac{21}{40}+\frac14+\frac38-\frac76\right)\sqrt n
                 =-\frac{\sqrt n}{60},
\]
using $\log 2>2/3$. This completes the proof.
\end{proof}

\subsection{Bounds at specific dimensions}

One can also take the minimum of the three local estimates at each rank before using Lemma~\ref{lem:descent}. In particular this retains the Fourier estimate at small ranks where its dependence on $j$ is favorable. Here is a version that can be evaluated with integer arithmetic.

Let $k_n$ be the least integer with $2^{k_n}\ge 2n$, and define positive numbers $B_j^+$ and $D_j^+$ by
\[
       (B_j^+)^2=\frac{35m^3(m-j)}{2j^2},\qquad
       (D_j^+)^2=\frac{49 k_n m^2(m-j)^2}{20 j^2}.
\]
Then $B_j\le B_j^+$ and $D_j\le D_j^+$, since $\tau<7/2$ and $\log 2<7/10$. Put $W_j=\min\{F_j,B_j^+,D_j^+\}$. All three sequences decrease, as does $W$. By \eqref{eq:slice} and integrality,
\begin{equation}\label{eq:table}
          H(v)\le\U(W),\qquad
          \U(b):=\sum_{s=1}^n
          \floor{\binom ns \sqrt{s/n}\,P_{n-s}(b)} .
\end{equation}
The floor is taken after summing the estimate over subsets of a given cardinality. A bound on their average need not hold for each individual subset.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$n$ & $\binom{n+1}{2}^{d}$ & $\U(F)$ & $\U(B^+)$ & $\U(W)$ & $(7n)^d$\\
\midrule
  14 & 26 & 18 & 27 & 18 & 25\\
  15 & 29 & 20 & 29 & 20 & 28\\
  20 & 44 & 30 & 42 & 30 & 40\\
  50 & 152 & 104 & 126 & 104 & 124\\
 100 & 366 & 251 & 283 & 251 & 281\\
 200 & 856 & 590 & 627 & 580 & 626\\
 500 & 2543 & 1770 & 1769 & 1682 & 1768\\
1000 & 5693 & 3988 & 3839 & 3692 & 3841\\
\bottomrule
\end{tabular}
\caption{Each entry after $n$ is the floor of the base-ten logarithm of the indicated bound for $H(v)$. The first bound is from \cite[Theorem A]{MSS}.}
\label{tab:compare}
\end{table}

To reproduce Table~\ref{tab:compare}, start with $p=1$ and process $k=0,\ldots,d$ in order. Add the integer square root of
$\floor{\binom nk^2(n-k)p/n}$ to a running total, then replace $p$ by $p b_{k+1}^2$ if $k<d$. The final total equals $\U(b)$. Compare it with consecutive powers of ten. No entry of the table is used in the proof.

\newpage
At $n=200$ the Fourier bound is the smaller of the two bounds $\U(F)$ and $\U(B^+)$. Taking the minimum rank by rank lowers the floor of the logarithm by another ten units. At $n=1000$ it saves over a hundred units even compared with $\U(B^+)$.

The estimates restrict a possible first counterexample without excluding the whole remaining region. For instance, $v=(1,\ldots,n)$ has $M(v)=1/(n+1)$ by the spacing of $0,t,\ldots,nt$ on the circle, with equality attained at $t=1/(n+1)$. It satisfies $H(v)\le n(2^n-1)<(An)^d$ for $n\ge2$, since $2^n\le4^{n-1}$ and $A>4$. Thus the remaining region includes lists attaining the conjectured threshold exactly.

\end{document}